\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Luke},pdftitle={A Combinatorial 3/10 Lower Bound for the 1/3--2/3 Conjecture},pdfcreator={}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\title{A Combinatorial \(3/10\) Lower Bound for the \(1/3\)--\(2/3\) Conjecture}
\author{Luke\\\small\texttt{OpenPGP: 82C6 65A0 F85E 0FFA 1735 B4EC C631 F3C6 C291 455A}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
\textbf{Theorem.} Every finite partially ordered set that is not a chain has elements \(x,y\) such that, for a uniformly random linear extension \(f\), \[
 \boxed{\qquad\frac{3}{10}<\Pr(f(x)<f(y))<\frac{7}{10}.\qquad}
\] This is a computer-assisted proof. The coefficients of the finite inequalities are supplied with the proof. Only integer and rational arithmetic is needed to check them. The argument is uniform in the size, width and incomparability range of the poset. The \(1/3\) conjecture remains open in this work.

\end{abstract}
\hypertarget{the-argument-in-outline}{%
\section{The argument in outline}\label{the-argument-in-outline}}

The preceding 29/100 bound~\cite{Luke029} used order-polytope variance and Laplace-transform estimates. Here overlapping blocks propagate the order constraints, and an actual rank statistic carries a fixed error through the induction.

For a pair let its balance be the smaller of its two order probabilities. Write \(\delta(P)\) for the maximum over distinct pairs. List labels \(v_1,\ldots,v_n\) by increasing mean rank \(h(v)=\mathbf E f(v)\), with ranks starting at one. Suppose for a contradiction that all pair balances are at most \(a=3/10\). The packed-height inequalities of Brightwell, Felsner and Trotter (BFT)~\cite[Section 2]{BFT} imply that the heights are distinct, every comparison in this order reverses with probability at most \(a\), and successive mean ranks differ by at least \(.85\).

Take the rightmost maximizer \(m\) of \(h(v_i)-i\) and let \(u_j=v_{m+j}\). This use of displacement is related to the finite-boundary arguments of Aires, Chan, Pak and Panova~\cite{ACPP} and Peng and Wu~\cite{PW}. The maximum is positive. The displacements sum to zero, and if they were all zero then \(v_1\) would have rank one almost surely, \(v_2\) would then have rank two almost surely, and so on. This would force a chain.

Append seven labels forming a chain above the whole poset. This preserves all original ranks, adds zero displacements and keeps \(m\) unchanged. We continue to use the same notation. Define \[
 H_j=h(u_j)-h(u_0)-j,\qquad H_0=0,\qquad H_j<0 \quad (j\ge1).
\] Every inequality concerns the uniform extension of the whole enlarged poset. In particular we never replace the marginal on a block by the uniform extension of the induced order.

For \(r\ge6\) write \(P_r\) for the following assertion on \(u_0,\ldots,u_{r-1}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each \(H_j\) is in \([-1/4,0]\).
\item
  Consecutive labels are incomparable. All pairs at index distance two or at least four are comparable.
\item
  Among index distances of three, the comparisons \(u_i<_P u_{i+3}\) and \(u_{i+2}<_P u_{i+5}\) cannot both be missing.
\end{enumerate}

The finite inequalities below prove \(P_6\) and the following bound on an \textbf{actual order statistic}. If \(S_3\) is the fourth smallest of the first six ranks, then \[
 \mathbf E S_3\ \ge\ h(u_0)+3-.111.                              \tag{1}
\] The index convention for sorted ranks starts at zero. The implication \(P_r\Rightarrow P_{r+1}\) is checked on overlapping blocks of the last six old labels and the next label. These blocks use (1) at arbitrary distances from \(u_0\). The reason this is possible is the following deterministic observation.

\textbf{Moving the fourth rank.} Assume \(P_r\). For \(2\le j\le r-3\), the rank in position \(j\) among the sorted first \(r\) ranks equals the median of the ranks of \(u_{j-2},\ldots,u_{j+2}\). Indeed, every label before the five in index order precedes at least three of the five in the extension. When \(j\ge3\), even \(u_{j-3}\) precedes \(u_{j-1},u_{j+1},u_{j+2}\). Dually, every label after the five follows at least three of the five. Thus exactly \(j\) ranks precede the median. In particular position three is still the original \(S_3\). Write \(S_j\) for the rank in position \(j\). Distinct integer ranks give \[
 S_j\ge S_3+j-3,\qquad \mathbf E S_j\ge h(u_0)+j-.111
 \quad(3\le j\le r-3).                                         \tag{2}
\] The error does not accumulate. When \(r=6\) the first induction step uses \(H_0=0\) instead. For \(r\ge7\) it uses (2) at \(j=r-4\), the middle index of the first five of the last six labels.

After the induction reaches the first appended label, assertion 2 contradicts its comparability with every earlier label. This proves the theorem once we supply the base and step inequalities. The rest of the proof gives the precise finite tests and how to reproduce them.

\hypertarget{packed-heights-and-reverse-distances}{%
\section{Packed heights and reverse distances}\label{packed-heights-and-reverse-distances}}

Orient an incomparable pair \(x,y\) so that \(p=\Pr(D<0)\le a=.30\), with \(D=f(y)-f(x)\), and set \(t=\Pr(D=-1)/p\). Reverse adjacency is possible since contracting the incomparable labels to one creates no directed cycle and the contracted label can be expanded in either order.

Use \(\mathbf E D\ge H(p,t)\) from \href{https://trotter.math.gatech.edu/papers/97.pdf}{BFT, Lemmas 2.1--2.3 and equations (2.9)--(2.10)}. This function is distinct from the indexed deviations \(H_j\). Write \(A_k=(1+t)^{k-1}(1+2t)\), \(B_k=(1+t)^{k-1}(1+2t+2t^2)\). Take the least \(k\ge1\) with \(1/p\le B_k\). Then \[
 H(p,t)=
 \begin{cases}
 k+1-p(1+t)^{k+1}/t & 1/p\le A_k,\\
 k+3/2-p(1+t)^{k-1}(4t^2+5t+2)/(2t)&1/p>A_k.
 \end{cases}
\] At fixed \(t\) these pieces agree at the joins and decrease as \(p\) increases. Hence we may substitute \(p=a\). The only exception to decreasing dependence on \(t\) in BFT occurs on the second branch at \(k=1\). There \(a(1+2t+2t^2)\ge1\), so \(t>.60\), and on this branch \[
 H(a,t)-H(a,1)=a(1-t)(2t-1)/t\ge0.
\] Thus \(\mathbf E D\ge H(a,1)=(5-11a)/2=.85=g_0\). Comparable gaps are at least one. This proves the stated facts about the height order. For \(0<r\le .60\) we also have \[
 H(a,r)>\mathbf E D\quad\Longrightarrow\quad t>r.                \tag{3}
\] The function \texttt{packed\_height} in \nolinkurl{verify_poset_030_peak.py} takes \(t\) first. It goes through the intervals up to \(A_{k+1}\) and chooses the second branch at \(k\) or the first at \(k+1\) according as \(1/p\le B_k\) or not. Here \(1/p>A_1\) always.

\hypertarget{the-first-five-labels}{%
\section{The first five labels}\label{the-first-five-labels}}

Write \(ij\) for the strict relation \(u_i<_P u_j\), always including relations implied by transitivity. The claim for the first five labels is that their strict relations are \(02,04,13,24\) and one or both of \(03,14\).

The choice of \(m\) gives \(h(u_1)-h(u_0)<1\), so \(u_0\parallel u_1\). For a block of \(k\) labels beginning at \(u_s\), with \(s=0\) or 1 and \(k+s\le5\), use local indices starting at zero and write \(D_{ij}=f(u_{s+j})-f(u_{s+i})\). Then \[
 \mathbf E D_{ij}\le j+s-(i+s)g_0=:c_{ij}(s).
\] Indeed the height of the later label is at most \(h(u_0)+j+s\), and the earlier label has height at least \(h(u_0)+(i+s)g_0\). For incomparable pairs the following lower bounds \(r_{ij}\) on \(t\) apply at offset zero. Use the entry \(i+s,j+s\) at offset \(s\). Each entry satisfies \(H(a,r_{ij})>c_{ij}(0)\).

\begin{center}\small\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
\(ij\) & 01 & 12 & 23 & 34 & 02 & 13 & 24 & 03 & 14 & 04 \\
\midrule
\(r_{ij}\) & .529 & .372 & .292 & .241 & .145 & .131 & .120 & .085 & .080 & .060 \\
\bottomrule
\end{tabular}\end{center}

By Kahn and Saks~\cite{KS}, the conditional reverse distance has log-concave masses on an interval starting at one. Conditioning imposes the reversed comparison on the poset. The ratio of each tail to its first mass is a sum of products of successive mass ratios, hence is nonincreasing. Thus for \(r\le t\), \[
 \Pr(D\le-\ell-1)\le (1-r)\Pr(D\le-\ell),\qquad \ell\ge1 .
\] For an integer cutoff \(C\ge3\) define \[
 A_{ij}=(D_{ij})_+-\sum_{\ell=1}^{C-1}\mathbf1_{D_{ij}\le-\ell}
       -\mathbf1_{D_{ij}\le-C}/r_{ij}.
\] Summing the geometric tail gives \(\mathbf E A_{ij}\le\mathbf E D_{ij}\). Use \(A_{ij}=D_{ij}\) on comparable pairs.

\hypertarget{moving-a-gap-of-arbitrary-length}{%
\section{Moving a gap of arbitrary length}\label{moving-a-gap-of-arbitrary-length}}

In a random extension record the order \(\pi\) of the block labels and the \(k-1\) gaps \(g\) between successive such ranks in chronological order, capped at \(C\). Write \(I(\pi,g)\) for the indicator of this cell. For \(2\le g_j<C\), let \(g^-\) decrease \(g_j\) by one and increase \(g_{j-1}\) by one if present, capped at \(C\). Define \(g^+\) using \(g_{j+1}\) instead. Then \[
 \mathbf E[I(\pi,g)-I(\pi,g^-)-I(\pi,g^+)]\le0.
\]

To prove this, call the chronological endpoints \(A,B\). Every label in the intervening word is either \(L\) (before the entire block in height order) or \(R\) (after it). This uses consecutiveness of the block in height order. Any neighboring \(RL\) can swap since it is reversed relative to the height order. The same holds for \(AL\) or \(RB\).

\begin{itemize}
\tightlist
\item
  If the word begins with \(L\), swap that label with \(A\), giving the left target.
\item
  If it begins and ends with \(R\), swap its last label with \(B\), giving the right target.
\item
  Otherwise its colors are \(R\alpha L\). Rearrange them to \(L\alpha R\), retaining the internal order of labels in each color. This can be done by adjacent \(RL\) swaps since the positions of all \(L\)'s weakly decrease, or equivalently the count of \(L\)'s in every prefix weakly increases. Now swap the final \(R\) with \(B\), giving the right target.
\end{itemize}

The left move is injective by reversing the adjacent swap. On the right, undo the final adjacent swap. If the recovered word begins with \(R\), the second case applied. Otherwise the third case applied, and the original colors \(R\alpha L\) and the two internal label orders determine the original word uniquely. Thus the right move is also injective. The two target indicators are added even if the cells coincide. No upper bound on the other gaps is needed.

\hypertarget{rational-certificates}{%
\section{Rational certificates}\label{rational-certificates}}

Each key of the weights file (\nolinkurl{poset_030_peak_costs.json}) in an ordinary case begins with \(k\) and continues with the strict relations \(ij\) in lexicographic order, including transitive relations. The entry supplies the cutoff \(C\) and positive integer weights. Each of the following score terms has nonpositive expectation. In the table, \(D=D_{ij}\), \(r=r_{ij}\) and \(r^+\) is an upper bound on \(t\) when used.

\begin{center}\small\begin{tabular}{@{}
  p{0.40\linewidth}
  p{0.55\linewidth}@{}}
\toprule
Key & Term \\
\midrule
\(\mathtt{p}ij\) & \(\mathbf1_{D<0}-a\) \\
\(\mathtt{g}ij\mathtt{::}\ell\) & \(\mathbf1_{D<-\ell}-(1-r)\mathbf1_{D\le-\ell}\), \(1\le\ell<C\) \\
\(\mathtt{m}ij\) & \(A_{ij}-c_{ij}(s)\) \\
\(\mathtt{b}j\) & \(\sum_{i=0}^{j-1} A_{i,i+1}-c_{0j}(s)\) \\
\(\mathtt{S}ij\) & \(\mathbf1_{|D|=2}-\mathbf1_{|D|=1}\) by \href{https://trotter.math.gatech.edu/papers/97.pdf}{BFT (2.4)} \\
\(\mathtt{t}ij\) & \(\mathbf1_{D=-1}-r^+\mathbf1_{D<0}\) \\
\(\mathtt{s}\pi g j\) & The preceding move difference, encoded by \(k\) order digits, \(k-1\) gap digits and one position digit \\
\bottomrule
\end{tabular}\end{center}

Capping all chronological gaps at \(C\) can only decrease the score. Any absolute distance changed remains at least \(C\), so the only changed terms are positive rank differences, which decrease. At fixed capped gaps, partition positions into maximal runs connected by gaps of one. Orders assigning the same label set to each run are equiprobable. Indeed any permitted permutation inside a run preserves every comparison to labels outside it, and its inverse restores the original extension. This holds even after fixing the exact ranks and exterior labels. Thus a strictly positive average score on each such class contradicts nonpositive expected score.

The antichain entry uses \(k=3,C=5\). Start with closed intervals \([.529,1]\), \([.372,1]\) for \(t_{01},t_{12}\). Each internal node gives the pair index \(i\) for \(i,i+1\), a split point in thousandths, and the left and right subtrees. At each leaf take the lower and upper endpoints for \(r,r^+\), leaving \(r_{02}\) unchanged. These are intervals for parameters of the original distribution. There is no conditioning of extensions on the intervals.

The suffix entry rules out the four-label order with the sole strict relation \(02\), at offset \(s=1\). These same bounds hold at offset zero because \(c_{ij}(0)\le c_{ij}(1)\). This eliminates both an initial four-label order and its occurrence on the last four of five labels.

The checker (\nolinkurl{verify_poset_030_peak.py}) enumerates all predecessor ideals for each next label starting with \(u_0\parallel u_1\). The only three-label survivor has relation \(02\). The four-label survivors have \(02,13\) and optionally \(03\). The five-label survivors are the three orders claimed above. Running the checker with Python 3 verifies 93 certificates, including 77 antichain leaves, with 16,514 orbit scores and minimum \(64/2645>0\).

\hypertarget{a-sixth-label-via-overlapping-blocks}{%
\section{A sixth label via overlapping blocks}\label{a-sixth-label-via-overlapping-blocks}}

\textbf{Proposition.} Under the same hypotheses \(u_5\) exists, satisfies \(05,15,35\) and is incomparable with \(u_4\). Also \(25\) holds whenever \(03\) is missing.

Use \(A=(u_0,\ldots,u_4)\) with gap cutoff three and \(B=(u_2,\ldots,u_5)\) with cutoff at least three. In the same height bounds \(c_{ij}(s)\) use \(s=2\) for \(B\), with additional lower thresholds \(.075,.110,.205\) for the reverse adjacency fractions on \(25,35,45\) respectively. Each satisfies the same packed height test as above.

For a given extension, project either block record onto the actual order and two gaps of \(u_2,u_3,u_4\), capping these gaps at three. The result \(J\) is identical in the two projections. Indeed each projected gap is the sum of the recorded gaps between its endpoints, capped again at three. Capping summands at any threshold at least three leaves this final value unchanged. Thus one may add an arbitrary signed function \(\Phi(J)\) to the score on \(A\) and subtract the same function from the score on \(B\) without changing their sum.

For \(i=2,3,4\), bound the height difference from \(u_0\) to \(u_i\) in \(A\) using either \(A_{0i}\) or the sum of \(A_{j,j+1}\) over the intervening steps. Similarly bound the height difference from \(u_i\) to \(u_5\) within \(B\), interpreting indices locally. Denote the two score terms by \(U,V\). Then \[
 \mathbf E[(U-5/2)+(V-5/2)]\le h(u_5)-h(u_0)-5\le0.
\] These scores can be computed separately on the two capped records. Their expectations still satisfy the displayed inequality because capping only decreases the individual scores. The same cancellation and height bounds apply to a sequence of overlapping blocks by using one transfer function on each overlap and summing the chosen height differences.

The integer certificates (\nolinkurl{poset_030_link_costs.json}) are indexed by the union of all strict relations visible in \(A\) or \(B\), in global indices. Each entry lists the cutoff of \(B\), the two local weight tables as above, the height terms, and \(\Phi\). In a height key the three digits after the word ``link'' are \(i\) and the two choices, zero for a single pair and one for successive steps. The final table gives a constant plus the entry for the three global order digits and two gap digits of \(J\), with missing entries zero. The checker adds the weighted \(U-5/2\) terms and \(\Phi\) to the score on \(A\), and the corresponding \(V-5/2\) terms and \(-\Phi\) on \(B\).

The total expected score is nonpositive. Checking that each of the two scores has strictly positive average on every class in its own block yields a contradiction. Neither independence nor equiprobability after conditioning on the other block is required. The checker (\nolinkurl{verify_poset_030_links.py}) extends each five-label survivor by every predecessor ideal for \(u_5\). It verifies 13 pairs of tables over 10,152 orbit averages with minimum \(657/8200\). Five orders remain and each satisfies the proposition, including \(u_4\parallel u_5\). This also rules out the use of any adjoined label.

\hypertarget{six-starting-height-bounds-and-the-fourth-rank}{%
\section{Six starting height bounds and the fourth rank}\label{six-starting-height-bounds-and-the-fourth-rank}}

For six labels there are five remaining sets of relations. Start with all pairs at distance at least two. Omit the distance-three pairs whose starting indices are in one of \[
 \varnothing,\quad\{0\},\quad\{1\},\quad\{2\},\quad\{1,2\}.
\] These are exactly the possibilities from the two preceding tests. They already obey the structural assertions in \(P_6\).

Use the full six-label block with cutoff three. The additional packed thresholds \(r_{05},r_{15}\) are \(.046,.057\), respectively. They are checked by (3) as above. We have \(H_0=0\) and \(H_1\ge-.15\). For each of the five orders we verify five scores, each the sum of nonnegative multiples of the previous score terms and \textbf{one} extra term. The five extra terms are \[
 10^5(A_{0i}-i+1/4)\quad(2\le i\le5),\qquad
 10^5(S_3-f(u_0)-2.889).
\] Here \(A_{0i}\) means the signed rank score defined for a pair. The fourth rank always follows \(u_0\), which has at least three successors among the six. Consequently clipping the chronological gaps cannot increase the fourth-rank term. Strictly positive orbit averages imply strictly positive expectation of each extra term before clipping. Using \(\mathbf E A_{0i}\le h(u_i)-h(u_0)\) proves \(H_i>-1/4\). The last term proves (1).

The base checker (\nolinkurl{verify_poset_030_base.py}) reads the weights (\nolinkurl{poset_030_base_costs.json}) indexed by the concatenated starting indices of the omissions, then by \(i\) or the word ``anchor''. The 25 tables give 49,995 orbit averages with minimum \(89/2\). This proves the base case.

\hypertarget{appending-the-next-label}{%
\section{Appending the next label}\label{appending-the-next-label}}

Let \(k\ge6\), assume \(P_k\), and suppose \(u_k\) exists. Use local indices \(0,\ldots,6\) for \(x_i=u_{k-6+i}\) and write \(b_i=H_{k-6+i}\). The first six labels of this block have \(b_i\in[-.25,0]\). We have \(b_6\le0\). Now write \(ij\) for \(x_i<_P x_j\) and \(D_{ij}=f(x_j)-f(x_i)\). Then \[
 \mathbf E D_{ij}=j-i+b_j-b_i\le j-i+.25\qquad (0\le i<j\le6).     \tag{4}
\] For distances \(1,2,3,4\) between incomparable labels, the lower thresholds for the conditional reverse adjacency fraction are \[
 r_1=.317,\quad r_2=.123,\quad r_3=.077,\quad r_4=.055 .
\] The packed height test (3) checks \(H(.30,r_d)>d+.25\). These thresholds are independent of the offset of the block.

The labels \(x_3,x_4,x_5\) have precisely one comparison, \(35\). On appending \(x_6\) the possible predecessor sets among them are the six ideals of that order. The four-label certificates below rule out the empty set and both ideals containing \(x_5\). This leaves the following three possibilities.

\begin{itemize}
\tightlist
\item
  If the set is \(\{x_3\}\), the three-block certificate called ``weak'' gives a contradiction.
\item
  If the set is \(\{x_4\}\), then \(26\) holds by transitivity. When \(14\) is missing, the certificate called ``hole'' gives a contradiction. When \(14\) holds, the certificate called ``strong'' rules out \(b_6\le-.25\).
\item
  If the set is \(\{x_3,x_4\}\), again \(26\) holds, and the certificate called ``full'' rules out \(b_6\le-.25\).
\end{itemize}

Thus \(46\) holds and \(56\) is missing. At least one of \(14,36\) holds, so \(16\) follows by \(46\) or \(13\), respectively. Every earlier label at distance at least four from the new label lies below it. Indeed even distances follow by steps of two, and odd distances at least five by a step of five into \(x_6\) preceded by steps of two. The only new possible omission at distance three begins at \(x_3\), and the omission beginning two indices earlier at \(x_1\) cannot occur simultaneously. In each surviving case \(b_6>-.25\), so this proves \(P_{k+1}\).

\hypertarget{the-induction-certificates}{%
\section{The induction certificates}\label{the-induction-certificates}}

The checker (\nolinkurl{verify_poset_030_induction.py}) uses the integer tables (\nolinkurl{poset_030_induction_costs.json}) and the same orbit averaging as the first five labels. We spell out the score changes.

For a block of consecutive height labels record its chronological order and chronological rank gaps capped at an integer \(C\ge3\). For \(i<j\) in the block put \[
 N_{ij}=\sum_{\ell=1}^{C-1}\mathbf1_{D_{ij}\le-\ell}
       +\mathbf1_{D_{ij}\le-C}/r_{j-i},\qquad A_{ij}=(D_{ij})_+-N_{ij}.
\] Take \(N_{ij}=0\) for comparable pairs. The reverse tail estimate gives \(\mathbf E N_{ij}\ge\mathbf E(-D_{ij})_+\), hence \(\mathbf E A_{ij}\le\mathbf E D_{ij}\). Capping chronological gaps preserves \(N_{ij}\) and can only decrease the positive part. Use the keys \(\mathtt{p},\mathtt{g},\mathtt{S},\mathtt{s}\) from the five-label proof with the new thresholds. All have nonpositive expected score, including the moves involving gaps of lengths three and four.

\hypertarget{four-labels}{%
\subsection{Four labels}\label{four-labels}}

The local tables use \(x_3,\ldots,x_6\), renumbered from zero. Each table is indexed by all strict comparisons in those local indices. In the keys \(\mathtt{m}ij\) and \(\mathtt{b}j\) the upper bounds now come from (4). Thus the terms in the local numbering are \(A_{ij}-(j-i)-.25\) and \(\sum_{i=0}^{j-1}A_{i,i+1}-j-.25\), respectively. Each score has strictly positive minimum orbit average, excluding the three indicated ideals. The checker verifies 1,289 class averages over the three tables, with minimum \(33839/158500\).

\hypertarget{three-overlapping-blocks}{%
\subsection{Three overlapping blocks}\label{three-overlapping-blocks}}

Write \[
 W_0=[0,4],\qquad W_1=[1,5],\qquad W_2=[s,6].
\] The first two blocks use cutoff three. For ``weak'' take \(s=3\) and cutoff four for the last block. In that case the relation \(26\) need not be known and is never used. For all other cases take \(s=2\) and cutoff three. Each key begins with three bits indicating omissions at \(03,14,25\), followed by the case name. The suffix ``base'' denotes \(k=6\), when \(b_0=0\). For every other step \(k\ge7\), we use (2) instead. In each table entry the first three dictionaries contain positive integer weights on terms in the corresponding blocks, using indices relative to the beginning of each block. The remaining two dictionaries give signed functions of the two overlaps.

A term \(\mathtt{m}ij\) in a block starting at \(d\), with local indices \(i,j\), stands for \[
 A_{d+i,d+j}-(j-i)+b_{d+i}-b_{d+j}.
\] This has nonpositive expectation by (4). The \(b\)-terms are constants independent of the extension.

For \(k\ge7\), write \(S\) for the median rank of \(x_0,\ldots,x_4\). By (2) with \(j=k-4\ge3\), we have \(\mathbf E S\ge h(u_0)+(k-4)-.111\). In \(W_0\) only, for \(i=2,3,4\), use the additional keys \(\mathtt{a}i\) with terms \[
 (f(x_i)-S)_+ - \mathbf1_{i<4}N_{i-1,i} -(i-2)-.111-b_i .
\] Indeed, \(x_0<_P x_2<_P x_4\) ensures \(f(x_4)\ge S\). If \(i=2\) or \(3\) and \(f(x_i)<S\), one of the first two chronological places is occupied by \(x_{i-2}\), the other by \(x_i\), since \(x_{i-2}<_P x_i\). Thus \(f(x_{i-1})\ge S\), and the negative part of \(f(x_i)-S\) is at most \((-D_{i-1,i})_+\). The expected sum of the first two terms is at most \(h(x_i)-\mathbf E S\), proving nonpositive expectation. The positive part can only decrease under capping.

For each consecutive pair of blocks, project onto their intersection, recording the order digits relative to the start of the intersection and then the chronological gaps capped at three. Add the signed dictionary value on the earlier block and subtract it on the later block, using zero for missing keys. Both projections yield the same record for each extension, by summing intervening recorded gaps and capping again. These contributions cancel exactly.

After collecting constants of the form \(\sum_{i=0}^6\alpha_i b_i\), take the minimum orbit average \(L_d\) of the remaining score in each block separately. Orders with the same set of labels in each consecutive run are equiprobable. Neither independence nor conditional equiprobability given the other blocks is required. The total expected score is at least \[
 \sum_{d=0}^2 L_d-\tfrac14\sum_{i=e}^5\max(0,\alpha_i)+\alpha_6 b^* ,
\] where \(e=1\) for \(k=6\) and \(e=0\) otherwise. The coefficient \(\alpha_6\) is nonpositive. Put \(b^*=0\) for ``weak'' and ``hole'', and \(b^*=-.25\) for ``strong'' and ``full'', in which we are ruling out \(b_6\le-.25\). This lower bound is strictly positive in every table, contradicting the nonpositive expected score.

The checker enumerates the six possible omission patterns and treats only the five permitted initial patterns when \(k=6\). It verifies 33 three-block certificates over 43,556 class averages with minimum combined bound \(63077/317000\). The calculations use rational arithmetic throughout.

\hypertarget{conclusion-and-verification}{%
\section{Conclusion and verification}\label{conclusion-and-verification}}

For each possible new label the induction either gives a contradiction directly or proves \(P_{k+1}\). Starting with \(P_6\) and stopping at the first appended label proves the theorem. The bound on the sorted ranks travels arbitrarily far because every successive sorted rank increases by at least one. No estimate that loses \(.111\) at each step would suffice.

To check the finite inequalities run the following in the directory containing the verification entry point (\nolinkurl{verify_poset_030.py}), its helper modules and the four weight files.

\begin{verbatim}
python3 -B verify_poset_030.py
python3 -B audit_poset_030.py
\end{verbatim}

The second checker (\nolinkurl{audit_poset_030.py}) uses integer-scaled scores, enumerates the transitive relation sets directly and evaluates the linear height expressions at all corners of the allowed box. Of the 79 transitive extensions by one label from the six structural patterns, 50 are excluded at the four-label stage. The remaining 29 feed into the overlapping-block tests. Several extensions have identical restrictions to the tested blocks, and the first induction step is handled separately.

The verification uses Python 3.11 with the standard library, with assertions enabled. The optimizer used to find the integer weights is not required. All decimals in the proof are exact. Across the 167 certificates the checkers recompute 121,506 orbit averages. The minima below refer to the scales of the given weights, so only their positivity matters.

\begin{center}\small\begin{tabular}{@{}lrrr@{}}
\toprule
Check & Certificates & Orbit averages & Least lower bound \\
\midrule
First five & 93 & 16,514 & \(64/2645\) \\
Sixth label & 13 & 10,152 & \(657/8200\) \\
Initial heights and fourth rank & 25 & 49,995 & \(89/2\) \\
Four-label step & 3 & 1,289 & \(33839/158500\) \\
Three overlapping blocks & 33 & 43,556 & \(63077/317000\) \\
\bottomrule
\end{tabular}\end{center}

The lower bound in the last row is the combined lower bound after minimizing in the three blocks and over the permitted height deviations. The proof uses classical mathematical inputs, in particular the BFT packed bound and Kahn--Saks log-concavity. The scripts check the finite inequalities. They do not formalize the mathematical reductions.

\end{document}